\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[letterpaper,top=1.04in,bottom=1.02in,left=1.03in,right=1.03in,headheight=14pt]{geometry}
\usepackage{xcolor,tikz,fancyhdr}
\usetikzlibrary{arrows.meta,decorations.markings,calc}
\definecolor{sea}{HTML}{00665C}
\definecolor{ink}{HTML}{18354B}
\definecolor{hot}{HTML}{A83D17}
\definecolor{axis}{HTML}{829CA9}
\definecolor{soft}{HTML}{E3F3EF}
\usepackage[font=small,labelfont=bf,margin=6pt]{caption}
\usepackage[colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea,pdfauthor={Adam Guetz}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\Crit}{Crit}
\DeclareMathOperator{\Meas}{Meas}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\row}{row}
\DeclareMathOperator{\Sing}{Sing}
\DeclareMathOperator{\inter}{Int}
\DeclareMathOperator{\Bl}{Bl}

\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\PS}{\mathbb P^1}
\newcommand{\ii}{\mathrm i}
\newcommand{\T}{\mathbb C^{*}}
\newcommand{\eps}{\varepsilon}
\newcommand{\abs}[1]{\lvert #1\rvert}

\allowdisplaybreaks[1]
\newcommand{\runningtitle}{Rank-two critical varieties}
\newcommand{\id}{\mathfrak a}

\newcommand{\supp}{\operatorname{Supp}}
\hypersetup{pdftitle={Openness and singularities of rank-two critical varieties}}
\title{Openness and singularities of\\rank-two critical varieties}
\author{Adam Guetz\thanks{Learned Response Labs. ORCID
\href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}.
\texttt{\href{mailto:learnedresponselabs@gmail.com}{learnedresponselabs@gmail.com}}.
See “A note on process” for authorship and review status.}}
\date{December 21, 2026}

\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{slashbig}{002F}
\pdfglyphtounicode{slashBig}{002F}
\pdfglyphtounicode{slashbigg}{002F}
\pdfglyphtounicode{slashBigg}{002F}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{bracerighttp}{23AB}
\pdfglyphtounicode{bracerightbt}{23AD}
\pdfglyphtounicode{bracerightmid}{23AC}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{uniondisplay}{22C3}
\pdfglyphtounicode{uniontext}{22C3}
\pdfglyphtounicode{tildewide}{0303}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{intersectiondisplay}{22C2}

\begin{document}
\maketitle
\begin{abstract}
A two-dimensional torus in $\Gr(2,4)$ meets the complex critical image
in four points, although the entire torus lies in the Zariski closure of
the positive cell. This gives a proposed negative answer to Galashin's
Problem~5.2(2). For a loopless rank-two cell, let $m$ count the distinct
second entries of its Grassmann necklace. The image is open for $m=2$ or
$m$ odd. For even $m\ge4$, exactly $2^{m-2}$ included points lie outside
its interior. They are the singularities on the open positroid chart
and the values with positive-dimensional gauge-fixed fibers. Keeping
a conic through the columns gives a small resolution. Keeping ratios
of products of polygon diagonals gives the other determinantal resolution.
We give equations and components for the closure of the omitted locus.
These results are proof candidates pending external review.
\end{abstract}

\section{Four points on a torus}\label{sec:four}
For a loopless bounded affine permutation $f$, write
\[
 Y_f=\Crit_f=\overline{\Crit_f^{>0}},\qquad
 I_f=\Crit_f^\circ=\Meas_f(\Theta_f^\circ),\qquad X_f=Y_f\cap\Pi_f^\circ .
\]
Here $Y_f$ is the Zariski closure of the positive critical cell and
$I_f$ is the image of the \emph{regular extension} on the admissible
complex parameters, with one representative fixed in each crossing
component. The open positroid variety is $\Pi_f^\circ$. In particular
$I_f\subset X_f$. We work over $\C$ with reduced
varieties and the relative Zariski topology unless indicated otherwise.
Problem~5.2(2) of \cite[p.~26]{Gal} asks to show that $I_f$ is open in $Y_f$
and to describe its complement by polynomial equations. The notation
$\Crit_f^\circ$ leaves that question open.

\begin{theorem}[Four points]\label{thm:four}
Take $f=f_{2,4}$, the affine shift by two of period four. Write $e_1,e_2$
for the standard basis and put
\[
 P(c,d)=\row(e_1,e_2,ce_1,de_2),\qquad
 S=\{P(c,d):c,d\in\T\}.
\]
Then $S\subset X_f$ and $S\cap I_f=\{P(c,d):c^2=d^2=1\}$. Thus
$I_f$ is not open in $Y_f$ and its complement cannot be cut out there
by polynomial equations.
\end{theorem}

The four points are values of the regular extension only. At each of their
parameters every graph sum vanishes. If one kept only the values given by a
nonzero graph vector, the image would be open
(Theorem~\ref{thm:classification}). The definition in \cite{Gal} includes
the extended values.

\begin{proof}
Write $[ij]=t_j/t_i-t_i/t_j$ for $i<j$ and $v(z)=(z^{-1},z)^{\mathsf T}$.
In the clockwise order $1^-,1^+,\ldots,4^-,4^+$ the arrow ending at $j^-$
starts at $(j-2)^+$. Its interior meets exactly the two neighbors'
arrows \cite[Def.~1.5]{Gal}. The admissible tuples satisfy
$t_j\ne0$ and $t_j^2\ne t_{j+1}^2$ cyclically. Fix $t_2=1$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.02,>=Stealth]
\begin{scope}[xshift=-3.85cm]
\draw[axis] (0,0) circle (1.78);
\foreach \i/\a/\from/\to/\col in {1/135/-45/135/sea,2/45/-135/45/hot,3/-45/135/-45/sea,4/-135/45/-135/hot}{
  \fill[ink] (\a:1.78) circle(1.5pt);
  \node at (\a:2.1){$b_{\i}$};
  \draw[\col,line width=1.05pt,-{Stealth[length=5pt]}] ({\from-9}:1.78) -- ({\to+9}:1.78);
  \fill[\col] ({\from-9}:1.78) circle(1.5pt);
}
\node[sea] at (157:1.27) {$1$};
\node[hot] at (67:1.27) {$2$};
\node[sea] at (-23:1.27) {$3$};
\node[hot] at (-113:1.27) {$4$};
\end{scope}
\begin{scope}[xshift=3.85cm]
\draw[axis] (0,0) circle (1.78);
\foreach \i/\a/\r in {1/135/.89,2/45/1.43,3/-45/.89,4/-135/1.43}{
  \coordinate (l\i) at (\a:1.78);
  \coordinate (w\i) at (\a:\r);
  \draw[ink,thick] (l\i)--(w\i);
  \fill[ink] (l\i) circle(2pt);
  \node at (\a:2.1){$b_{\i}$};
}
\coordinate (N) at (45:.89);
\coordinate (S) at (-135:.89);
\draw[ink,thick] (w1)--node[above] {$[34]$} (N)--node[right] {$[23]$} (w3)
   --node[below] {$[12]$} (S)--node[left] {$[14]$} (w1);
\draw[hot,very thick] (N)--(w2) (S)--(w4);
\node[hot] at (1.26,.55){$[24]$};
\node[hot] at (-1.26,-.55){$[24]$};
\foreach \i in {1,2,3,4}{\draw[draw=ink,fill=white,thick] (w\i) circle(3pt);}
\foreach \i in {N,S}{\fill[ink] (\i) circle(2.9pt);}
\end{scope}
\end{tikzpicture}
\caption{The chord test and a redrawing of the reduced graph of
\cite[Fig.~1(c)]{Gal}. Chords are indexed by their ends. The two short
edges marked $[24]$ have the same weight. The boundary spokes have weight one.}
\label{fig:disk}
\end{figure}

Consider the graph in Figure~\ref{fig:disk}. Call its four white vertices
$w_j$ in boundary order, the northeast black vertex $N$ and the southwest one $S'$.
Turning maximally left at white and right at black gives the following
interior paths, one from each boundary vertex.
\[
\begin{array}{c|l|c}
1&w_1,N,w_3&3\\
2&w_2,N,w_1,S',w_4&4\\
3&w_3,S',w_1&1\\
4&w_4,S',w_3,N,w_2&2
\end{array}
\]

The affine lift is $i\mapsto i+2$, of length zero. All vertices connect to
the boundary, there are no interior leaves, and matching boundary leaves
$1,2$ together with $Nw_3,S'w_4$ covers the interior once. The four boundary
regions, one at each interval $b_jb_{j+1}$, and the central square give five
disk faces. This is $2(4-2)+1-0$, exactly the reducedness criterion of
\cite[\S2.2]{Gal}. The paths also give both terminal labels at each interior edge.

In the order $12,13,14,23,24,34$ the matching sums are
\begin{equation}\label{eq:raw4}
 [24]\big([23],[24],[12],[34],[13],[14]\big).
\end{equation}
Indeed the pair $24$ leaves two choices with sum
$[14][23]+[12][34]=[13][24]$. The other five pairs have a single choice each.
The vector in parentheses consists of the minors of
\begin{equation}\label{eq:matrix4}
 W_4(t)=\big(v(t_2),v(t_3),v(t_4),-v(t_1)\big).
\end{equation}
Since $[23]\ne0$, these minors define a regular map on the whole slice.
Proposition~5.1 of \cite{Gal} identifies the measurement with the graph
where the graph is defined. Thus the two regular maps agree on the dense
open set $[24]\ne0$ and hence everywhere by separatedness. This is precisely
the cancellation in \cite[Exs.~1.13, 5.5]{Gal}. At $[24]=0$ the raw vector
is zero and has no projective class. Example~1.13 of \cite{Gal} treats
a family of such tuples, with $t_1=t_3$ and $t_2=t_4$, and states that ``for any
$f$-admissible $t\in(\mathbb C^*)^n$, there is a well-defined element
$\Meas_f(t)\in\Pi_f^\circ$''. Definition~1.14 there takes the image over
all admissible tuples.

For $t_j=\exp(\ii\theta_j)$ the brackets equal $2\ii$ times the sine
weights. Every matching contains two interior edges. Strictly increasing
angles of width below $\pi$ give positive measurements, and with
$\theta_2=0$ the free angles contain a box. Their phases are Zariski dense
in the slice, by the one-variable identity theorem applied successively.
They parameterize the positive image up to common rotation. Thus the
closure of the image of \eqref{eq:matrix4} is $Y_f$.

Every column in \eqref{eq:matrix4} satisfies $xy=1$. After any row change
some homogeneous quadratic form $Q$ still takes value one on all four.
For $P(c,d)$ this forces
\[
 1=Q(ce_1)=c^2 Q(e_1)=c^2,\qquad 1=Q(de_2)=d^2.
\]
Conversely, for either sign in each position use
$t=(-d\lambda,1,\lambda,c)$ with $\lambda\in\T\setminus\{\pm1\}$.
The first two columns are independent and the last two are the required
multiples. These lifts all have $[24]=0$.

To see the whole torus in the closure consider
\[
 C(\rho)=
 \begin{pmatrix}1&\rho&c&\rho/d\\ \rho&1&\rho/c&d\end{pmatrix}.
\]
At $\rho=0$ every cyclic minor is nonzero. For small nonzero $\rho$,
dividing row two by $\rho$ gives \eqref{eq:matrix4} with
$t=(-d/\rho,1,1/\rho,1/c)$, admissible by the cyclic minors.
The limit is $P(c,d)$. Even if one requires every raw coordinate along
the approaching curve to be nonzero, one can replace $c,d$ by
$c+\rho,d+\rho$ and shrink the punctured neighborhood. Both diagonal
brackets are then nonzero as well.

In the chart $p_{12}=1$, $c=-p_{23}$ and $d=p_{14}$, so $S$ is an
irreducible two-torus. Its intersection with $I_f$ is finite and nonempty.
In particular $P(1,1)$ is included, while $P(1+\rho,1)$ is omitted for
small nonzero $\rho$. This proves the assertions.
\end{proof}

\subsection{What remains after deleting four points}

For general loopless $f$ of rank two write $I_i=\{i,r_i\}$ for the
Grassmann necklace. Let $m$ be the number of distinct $r_i$ in $[n]$.
Write $O_f=\inter_{Y_f}I_f$ and $R_f=I_f\setminus O_f$.
Fibers below always refer to the gauge-fixed domain of \cite[eq.~(5.2)]{Gal}.

\begin{theorem}[Classification]\label{thm:classification}
If $m=2$, the parameter space and $Y_f=I_f$ are points. For $m\ge3$,
\[
 R_f=\Sing X_f=\{y\in I_f:\dim\Meas_f^{-1}(y)>0\},
 \qquad
 \abs{R_f}=\begin{cases}0&m\text{ odd},\\2^{m-2}&m\text{ even}.\end{cases}
\]
Each fiber over $O_f$ is a reciprocal pair. Each fiber over $R_f$ is
$\T\setminus\{\pm1\}$. The open set $O_f$ is exactly the union of the
images obtained where an individual reduced graph has nonzero raw vector.
On $X_f$ there is a projective small resolution with one exceptional
$\PS$ over each point of $R_f$.
\end{theorem}

The proof separates three questions. Section~\ref{sec:active} identifies
the columns that can vary. Section~\ref{sec:pencil} recovers the image
and the fibers by keeping a conic through them. Sections~\ref{sec:geometry}
and~\ref{sec:raw} give the resolution and the assertion about graphs.
Section~\ref{sec:boundary} describes the entire projective boundary,
including singularities invisible on the chart. Section~\ref{sec:ideal}
compares the two resolutions via products of polygon diagonals.

The four-label construction also occurs in \cite{allparts}, where the
other parts of Problem~5.2 are considered. No result from that paper is
needed here. In higher rank the equivalence between positive fiber
dimension and failure of interior can break down \cite{higher}.

\section{Which labels carry the parameters?}\label{sec:active}
Let $f:\Z\to\Z$ be bijective, $f(i+n)=f(i)+n$, $i<f(i)\le i+n$ and
$\sum_{i=1}^n(f(i)-i)=2n$. This includes coloops. In the affine necklace
of \cite[eq.~(2.3)]{Gal}, write
\[
 \widetilde I_i=\{f(p):p<i\le f(p)\}=\{i,\widetilde r_i\}.
\]
The cardinality stays constant as the cut advances, since one deletes
$i$ and adds $f(i)$. Summation over a period counts each interval
$(p,f(p)]$ up to translation, giving $2n$. Also $f^{-1}(i)<i$ and
$f(p)<i+n$ for $p<i$. Thus $i<\widetilde r_i<i+n$.

Let $\sigma_1<\cdots<\sigma_m$ be the distinct second entries modulo
$n$, called active labels. Set $s_j=t_{\sigma_j}$ and extend the
subscripts on active labels cyclically.

\begin{lemma}\label{lem:cycle}
The residue $r_i$ is the next active label strictly after $i$ in cyclic
order. For $m\ge3$ the crossing graph is the cycle on the active labels
together with the isolated inactive labels. For $m=2$ it has no edges.
\end{lemma}
\begin{proof}
If $\widetilde r_i>i+1$, moving the cut requires $f(i)=i+1$ and leaves
the second entry fixed. If $\widetilde r_i=i+1$, injectivity requires
$f(i)=\widetilde r_{i+1}>i+1$. Thus each value persists until the cut
reaches it, when it increases. Periodicity proves the first assertion,
and $r_i\ne i$ implies $m\ge2$.

An inactive $p$ gives the adjacent chord $(p-1)^+\to p^-$, which crosses
nothing. After deleting these chords the endpoints occur in the order
$a_1,b_1,\ldots,a_m,b_m$ with $a_j=(\sigma_j-1)^+$ and $b_j=\sigma_j^-$.
The arrow $a_j\to b_{j+1}$ has only $b_j,a_{j+1}$ strictly between its ends
in the clockwise direction. They belong to two different strands for
$m\ge3$ and the same strand for $m=2$. The chord crossing test gives the result.
\end{proof}

A coloop occurs only when $m=2$. In that case every parameter is fixed by the gauge. Two white stars, one
on each block $[\sigma_j,\sigma_{j+1})$, give matching coordinates one
on pairs from different blocks and zero otherwise. The face check is
included in Lemma~\ref{lem:polygon}. This handles the point case.
Suppose henceforth that $m\ge3$. Fix all inactive parameters and $s_1$
to one. The resulting domain is
\[
 P=\{s\in(\T)^m:s_1=1,\ s_j^2\ne s_{j+1}^2\text{ for all cyclic }j\}.
\]
The active positive phases have angles
$0=\theta_{\sigma_1}<\dots<\theta_{\sigma_m}<\pi$ by the crossings,
including the last edge. The isolated angles are zero in this gauge.

\begin{proposition}[Signed repetition]\label{prop:repeat}
Write $r_i=\sigma_{\ell(i)}$ and $\eps_i=1$ if $r_i>i$, $-1$ otherwise.
Set
\[
 (Dz)_i=\eps_i z_{\ell(i)},\qquad W(s)=(v(s_1),\ldots,v(s_m)).
\]
Let $I$ be the image of $M(s)=\row W(s)$ on $P$, $Y=\overline I$ in
$\Gr(2,m)$, $U=\{p_{j,j+1}\ne0\text{ for all cyclic }j\}$ and $X=Y\cap U$.
The induced closed embedding on planes satisfies
\[
 \Meas_f(t)=D_*M(s),\qquad
 I_f=D_* I,\qquad Y_f=D_* Y,\qquad X_f=D_* X.
\]
\end{proposition}
\begin{proof}
In the affine curve of \cite[eqs.~(6.1)--(6.2)]{Gal} the product at $i$
has the single index $\widetilde r_i$. The rule
$\widetilde t_{p+n}=-\widetilde t_p$ gives the function
\[
 \frac{\eps_i}{2\ii}
       (z\,s_{\ell(i)}^{-1}-z^{-1}s_{\ell(i)}).
\]
To check the additional hypothesis of \cite[Def.~6.1, Thm.~6.2]{Gal},
read the specified counterclockwise endpoint order clockwise, starting
at the first start. It becomes first start, second end, second start,
first end. Each arrow's clockwise arc must contain the other start.
An adjacent chord is impossible, and for two active arrows each would
have to be the successor of the other. This cannot happen for $m\ge3$.
Thus all admissible tuples here meet the hypothesis. The two Laurent
modes span the row space, as is seen by evaluating at $z=1,\ii$.
Neighboring columns are independent since $\det(v(s),v(t))=t/s-s/t$.

The positive comparison follows either from \cite[Cor.~6.3]{Gal}
or from the contracted polygon graph below. We use the contraction
convention of \cite[\S4.3]{Gal} for phase comparisons. The phase
chamber contains a product of open arcs in the free variables and is
Zariski dense as in Theorem~\ref{thm:four}. Common scaling of $s$ acts
by a row change. Selecting a copy of each column and undoing its sign
splits $D$, so $D_*$ is an isomorphism onto the closed Grassmannian of
planes in its range. This gives the first three identities.
Finally the necklace minors indexed by $\{i,r_i\}$ test the open
positroid stratum inside its closure \cite[eq.~(2.4)]{Gal}.
They pull back up to signs to the pairs $\ell(i),\ell(i)+1$ because
$r_{r_i}$ is the next active label. Every pair occurs.
\end{proof}

\begin{example}\label{ex:split}
The affine window $(4,3,5,7,6,9,8)$ has active labels $2,4,5,7$.
The seven arguments of $v$ in measured order are
\[
 (t_2,t_4,t_4,t_5,t_7,t_7,-t_2).
\]
The block containing $7,1$ straddles the cut. Its two copies have
opposite signs. Here the count in Theorem~\ref{thm:classification}
is four even though $n$ is odd. For the top cell all labels are active.
\end{example}

\section{Keeping a conic through the columns}\label{sec:pencil}
Use the effective coordinates of Proposition~\ref{prop:repeat} and
normalize $C_1=e_1$, $C_2=e_2$ on $U$. For $C_i=(x_i,y_i)^{\mathsf T}$
put
\begin{equation}\label{eq:H}
 h_i=x_i y_i,\qquad A_i=1-x_i^2-y_i^2,\qquad
 H(C)=\begin{pmatrix}h_3&\dots&h_m\\ A_3&\dots&A_m\end{pmatrix}.
\end{equation}
A homogeneous quadratic form taking value one at both basis vectors
has the form $q_\beta(x,y)=x^2+\beta xy+y^2$.
Keeping the parameter, including its point at infinity, gives
\[
 Z=\{(C,[u:v])\in U\times\PS:uA_i=vh_i\ (3\le i\le m)\}.
\]
Write $\pi$ for projection to $U$, $b$ for projection to $\PS$ and
$\beta=v/u$ on the finite patch. Put
\[
 B=\PS\setminus\{-2,2,\infty\},\quad G=b^{-1}(B),\quad
 L=\T\setminus\{\pm1\}.
\]

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=.93]
\foreach \i/\val in {0/0,1/2,2/-2,3/\infty}{
\begin{scope}[shift={({4.05*\i},0)}]
\draw[axis] (-1.48,0)--(1.48,0) (0,-1.4)--(0,1.4);
\ifnum\i=0 \draw[sea,thick] (0,0) circle (1);\fi
\ifnum\i=1 \draw[sea,thick] (-.36,1.36)--(1.36,-.36) (-1.36,.36)--(.36,-1.36);\fi
\ifnum\i=2 \draw[sea,thick] (-1.36,-.36)--(.36,1.36) (-.36,-1.36)--(1.36,.36);\fi
\ifnum\i=3 \draw[sea,thick] (-1.42,0)--(1.42,0) (0,-1.36)--(0,1.36);\fi
\foreach \x/\y in {0/1,1/0,0/-1,-1/0} \fill[hot] (\x,\y) circle (2.3pt);
\node at (0,-1.75) {$\beta=\val$};
\end{scope}}
\end{tikzpicture}
\caption{Real slices of the pencil. The signed axis vectors lie on every
member. The three degenerate members account for every omitted point of $X$.}
\label{fig:pencil}
\end{figure}

\begin{proposition}[The two choices of parameter]\label{prop:double}
There is an isomorphism $P\simeq G\times_B L$ over $U$, where
$L\to B$ sends $\lambda$ to $\lambda+\lambda^{-1}$. In particular
$P\to G$ is a finite \'etale double cover and $I=\pi(G)$.
\end{proposition}
\begin{proof}
Use the basis $v(1),v(\lambda)$ with $\lambda=s_2$.
The two equations for each normalized column are
\begin{equation}\label{eq:inv}
 s_i=x_i+\lambda y_i,\qquad s_i^{-1}=x_i+\lambda^{-1}y_i.
\end{equation}
Their product says $A_i=\beta h_i$ with $\beta=\lambda+\lambda^{-1}$.
Conversely for either root of $\lambda^2-\beta\lambda+1=0$,
\eqref{eq:inv} defines nonzero $s_i$ with the required reciprocals.
The determinant $\lambda-\lambda^{-1}$ is nonzero, so adjacent
independence enforces all inequalities. The formulas are regular
in both directions. The monic quadratic has invertible discriminant
on $B$. The deck involution simultaneously inverts all parameters.
\end{proof}

\begin{proposition}[Closure on the chart]\label{prop:closure}
The space $Z$ is smooth and irreducible of dimension $m-1$,
and $\pi$ is projective and birational onto
\[
 X=\{C\in U:\rank H(C)\le1\}.
\]
On the rank-one locus the inverse records any nonzero column
$[h_i:A_i]$.
\end{proposition}
\begin{proof}
At finite $\beta$ each equation $q_\beta(C_i)=1$ has nonzero
gradient in its own pair of coordinates, by Euler's identity. This
works also at $\beta=\pm2$. At infinity use $h_i-(u/v)A_i=0$.
The gradient of $xy$ is nonzero at a nonzero axis vector and the
cyclic minors exclude zero columns. The relative Jacobian has full
row rank. Thus $b$ is smooth of relative dimension $m-2$. The
three excluded fibers have dimension at most $m-2$, so $G$ is dense.
It is irreducible by Proposition~\ref{prop:double}, as the image of
an open subset of a torus.

Projection from the closed incidence in $U\times\PS$ is projective.
Its image equals $\overline{\pi(G)}^{\,U}=X$ and consists exactly
of matrices whose columns in \eqref{eq:H} share a line. The formula
for the inverse is regular on the indicated patches. The rank-one
locus is nonempty, for instance at $s_j=j$.
\end{proof}

\begin{proposition}[Interior and fibers]\label{prop:interior}
Put $D_i=A_i^2-4h_i^2$. Then
\[
 O=\inter_Y I=X\cap\bigcup_{i=3}^m\{h_iD_i\ne0\},\qquad
 I=O\sqcup R,\qquad R=\{C\in U:H(C)=0\}.
\]
For odd $m$, $R$ is empty. For even $m$ it consists of the
$2^{m-2}$ signed alternating axis configurations. The fibers are
as follows.
\[
\begin{array}{@{}lccc@{}}
\toprule
  \text{Value}&\text{Conic choices in }B&\pi\text{-fiber}& M\text{-fiber}\\
\midrule
 O &1&\text{point}&\{s,s^{-1}\}\\
 R &B&\PS&L\\
 X\setminus I&0&\text{point}&\varnothing\\
\bottomrule
\end{array}
\]
There are no measured values in $Y\setminus X$.
\end{proposition}
\begin{proof}
If $H$ has rank one, a good parameter exists precisely when
some $h_i\ne0$ and $\beta=A_i/h_i$ differs from $\pm2$.
This is the displayed open test, and the lifts follow from
\eqref{eq:inv}. The fiber at infinity in the pencil has
$h_i=0$ for all $i$. Its columns lie on the axes. They must alternate,
including across the last edge. This is impossible for odd $m$.
For even $m$ its image is the full torus
\[
 T_m=\{C_i=z_i e_1\ (i\text{ odd}),\quad C_i=z_i e_2\ (i\text{ even})
      : z_1=z_2=1,\ z_i\in\T\}.
\]
Here $H=0$ exactly for $z_i^2=1$ for all $i$. At such a point every
parameter works and $s_2=\lambda$ is arbitrary in $L$. At every
other point only infinity works. Varying $z_3$ to $z_3(1+t)$
on the torus approaches each sign point through omitted values.
This excludes all of $R$ from the relative interior and proves the formula.
\end{proof}

\begin{example}[Four, five and six labels]\label{ex:small}
In measured order in Theorem~\ref{thm:four}, the same pencil applies
after taking $(s_1,s_2,s_3,s_4)=(1,t_3,t_4,-t_1)$ with $t_2=1$.
The full fiber of $P(c,d)$ for the four sign pairs is
$\{(-d\lambda,1,\lambda,c):\lambda\in L\}$.
In this order \eqref{eq:raw4} vanishes exactly when $p_{13}=0$, whereas a
larger fiber requires both $p_{13}=p_{24}=0$. At $(3,1,2,1)$
the raw vector vanishes but the canceled $p_{24}=[13]=-5/6$ and the
fiber has two points.
For $f_{2,5}$ there is no alternating cycle and the image is open.
For $f_{2,6}$ there are sixteen exceptional values. Explicitly, on the
alternating torus the columns are
$(e_1,e_2,ae_1,be_2,ce_1,de_2)$ and each of $a,b,c,d$ must be a sign.
\end{example}

The measurement is \'etale over $O$. Even as a map to its image it fails
to be open at each lift over $R$. Indeed take a neighborhood excluding one
other fixed good conic $\beta'$. Vary $s_3$ at the lift with the same
sign configuration and with $s_2$ above $\beta'$, keeping the other
coordinates fixed. This gives nearby rank-one data with unique parameter
$\beta'$. The image of the chosen neighborhood misses them all.

\section{Singularities and a small resolution}\label{sec:geometry}

\begin{theorem}\label{thm:small}
The singular locus of $X$ is $R$. At each of its points the complex
analytic germ is the vertex of the cone of $2\times(m-2)$ matrices of
rank at most one. The map $\pi:Z\to X$ is a projective small resolution.
The normal bundle of each exceptional curve is
$\mathcal O_{\PS}(-1)^{\oplus(m-2)}$.
\end{theorem}
\begin{proof}
The rank-one locus is smooth by Proposition~\ref{prop:closure}.
At a signed axis configuration one has
\[
 \det\frac{\partial(h_i,A_i)}{\partial(x_i,y_i)}
       =2(x_i^2-y_i^2)=\pm2 .
\]
Thus the entries of $H$ are local analytic coordinates in $U$. For
example, near a signed axis column $(a,b)^{\mathsf T}$ one recovers
$x\pm y=(a\pm b)\sqrt{1-A\pm2h}$ with both square roots near one.
The rank cone at zero contains every coordinate line, hence has tangent
dimension $2(m-2)>m-1$ since here $m\ge4$.
For $m=4$ the germ is an ordinary double point.

In these coordinates the incidence records a line in $\C^2$ and $m-2$
vectors on it. Near the full exceptional fiber this is the contraction
of the zero section of the indicated sum of tautological bundles.
The exceptional locus has codimension $m-2\ge2$. Also the locus with
fiber dimension at least one has codimension $m-1>2$ in $X$, with no
larger fibers. This gives the strict fiber inequality for smallness
as well \cite[\S3]{Zhang}. When $R$ is empty $\pi$ is an isomorphism.
\end{proof}

The differential detects the same locus. In the coordinates above the
projection on $G$ sends $(h,\beta)$ to $(h,\beta h)$. At $h=0$ its
kernel is the parameter direction. Proposition~\ref{prop:double} therefore
gives rank $m-2$ for the measurement at every lift over $R$, compared
with $m-1$ over $O$.

The two projections from $Z$ explain the topology. With $E=\pi^{-1}(R)$
one has
\[
 \pi^{-1}(I)=G\cup E,\qquad
 \pi\big(b^{-1}\{-2,2,\infty\}\big)=X\setminus O.
\]
Each exceptional line has good and degenerate parameters. Contracting
that line keeps its image in $I$ while omitted values accumulate there.

\begin{corollary}[Equations for the closure of the complement]\label{cor:missing}
Use oriented Pl\"ucker coordinates in the effective order and set
\[
 \Delta=\prod_{j=1}^m p_{j,j+1},\qquad
 H_i=-p_{2i}p_{1i},\qquad K_i=p_{12}^2-p_{2i}^2-p_{1i}^2,\qquad
 B_i=\Delta H_i(K_i^2-4H_i^2).
\]
Indices in $\Delta$ are cyclic. On the full projective variety $Y$,
\[
 \overline{Y\setminus I}^{\,Y}
    =V_Y(B_3,\ldots,B_m)=(Y\setminus I)\sqcup R
\]
as zero sets.
For $Y_f$ select one copy of each active coordinate and undo its sign.
For $f_{2,4}$ one can use measured order directly and take
$\Delta=p_{12}p_{23}p_{34}p_{14}$. The two degree-ten equations
$B_3=B_4=0$ cut out the closure, and its only included points are
$[1:0:d:-c:0:cd]$ for $c^2=d^2=1$.
\end{corollary}
\begin{proof}
On $\Delta\ne0$, $C_i=(-p_{2i},p_{1i})^{\mathsf T}/p_{12}$, so
$(h_i,A_i)=(H_i,K_i)/p_{12}^2$. The open test of
Proposition~\ref{prop:interior} is therefore the union of the principal
opens $B_i\ne0$ in $Y$. Every other point belongs to the closure
of the complement by the definition of interior. The four-label gauge
of Example~\ref{ex:small} accounts for the cyclic sign.
\end{proof}

\section{When do all graph measurements vanish?}\label{sec:raw}
A raw vector consists of the matching sums with the edge weights
of \cite[eq.~(1.4)]{Gal}. Its projective value exists when the vector
is nonzero. We first obtain the regular extension by matchings alone.

\begin{lemma}[Polygon graph]\label{lem:polygon}
For $m\ge3$ take a convex $m$-gon with white corner $w_j$ for each
cyclic block $B_j'=[\sigma_j,\sigma_{j+1})$ of leaves. Join $w_j$ to
the black boundary leaves of its block in order. In each triangle
of a triangulation $\mathcal T$ place a black center and join it to
its three corners. The resulting graph, without polygon sides or
diagonals, is reduced with strand permutation $f$.
\end{lemma}
\begin{proof}
A trip from a leaf followed by another in its block ends at the next
leaf. Starting from the last leaf before $\sigma_j$, it successively
visits the neighbors of $w_j$ in the triangulation, from $w_{j-1}$
to $w_{j+1}$. Each consecutive pair and $w_j$ form a triangle,
whose center turns the trip from the first neighbor to the second.
The last white vertex sends it to $\sigma_{j+1}$. These paths give
exactly the update in Lemma~\ref{lem:cycle}. In particular the leg
to $c$ in triangle $abc$ has terminal labels
$\sigma_{a+1},\sigma_{b+1}$.

Only $p-1$ with $p$ active can start an affine inversion. If its next
active label on the integer line is $p'$, the inversions end exactly
at $q-1$ for $p<q<p'$, where $f(q-1)=q$. Summing over the gaps gives
$\ell(f)=n-m$. Every component meets the boundary. A matching exists
by deleting ears down to one triangle, matching two corners to leaves
and the third to its center, then matching each restored tip to its center.
Euler's formula after adding the rim gives the disk face count
\[
 1+n+3(m-2)-(2m-2)=n+m-3=2(n-2)+1-\ell(f).
\]
There are no interior leaves, hence the criterion of \cite[\S2.2]{Gal}
applies. For $m=2$ the two stars have the same trip rule, where the
last leaf goes to the first in its block. A singleton is a coloop.
Matching one leaf per star gives the required matching, and the face
count is $n-1$ by the same formula.
\end{proof}

\begin{lemma}[The common factor]\label{lem:common}
For $m\ge3$ let $d_{ab}=[pq]$ where $p<q$ are
$\sigma_{a+1},\sigma_{b+1}$ sorted, and let $d_{aa}=0$. Write
$F_{\mathcal T}$ for the product of $d_{ab}$ over the internal
diagonals of $\mathcal T$. For $i<j$ in blocks $B'_a,B'_b$ the
matching sum is
\begin{equation}\label{eq:raw}
 Z_{ij,\mathcal T}=F_{\mathcal T}\,d_{ab}
   =F_{\mathcal T}\det\big(\eps_i v(t_{r_i}),\eps_j v(t_{r_j})\big).
\end{equation}
This is an identity of Laurent polynomials.
\end{lemma}
\begin{proof}
By the trip calculation the weight at the leg opposite $ab$ is $d_{ab}$.
In increasing corner order the numbers $d_{ab}$ are the minors of
$(v(s_2),\ldots,v(s_m),-v(s_1))$, so satisfy the cyclic Pl\"ucker relation.
The sum depends only on the corners used by the two leaves, with value
zero for a repeated corner. For a triangle it equals $d_{ab}$.

Remove an ear with tip $b$ and neighbors $a,c$. Use primes on the
smaller polygon. If the prescribed pair avoids $b$, the center must
match $b$, contributing $d_{ac}$. If the pair is $b,i'$ in corner
indices, the remaining two choices give
\[
 d_{bc} Z'_{i'a}+d_{ab}Z'_{i'c}
   =F'(d_{bc}d_{i'a}+d_{ab}d_{i'c})=F'd_{ac}d_{i'b}.
\]
This includes $i'=a,c$. In both cases $F_{\mathcal T}=F'd_{ac}$.
Finally, when the last block straddles the label cut, its early copies
precede all others and carry $+v(s_1)$, while its late copies follow
them and carry $-v(s_1)$. Both give the sorted bracket, proving the
second equality.

At positive ordered phases every diagonal factor is nonzero and
each matching uses $m-2$ interior edges. Thus the real and complex
vectors agree projectively there. The residual minors have a nonzero
necklace entry everywhere on $P$. As in \eqref{eq:raw4}, density and
\cite[Prop.~5.1]{Gal} now give Proposition~\ref{prop:repeat} without
the curve theorem.
\end{proof}

\begin{theorem}[Raw graph images]\label{thm:graphs}
The union over all reduced black-boundary graphs for $f$ of their
defined raw images on the admissible slice is $O_f$. For $m\ge3$
all raw vectors vanish at a tuple if and only if the active squares
take exactly two values.
\end{theorem}
\begin{proof}
First take a contracted graph in the sense of \cite[Def.~4.1]{Gal}.
Write $w,b$ for its interior white and black counts and $e$ for the
number of interior edges. A matching uses two boundary leaves, so
$w-b=2$. The face formula gives $1+n+e-w-b=n+m-3$, hence $e=2b+m-2$.
An interior black vertex cannot be adjacent to the black boundary.
The interior leaf rule and contraction force degree at least three.
Thus $3b\le e$ and $w\le m$.

Two leaves in distinct blocks can be used together by
Lemma~\ref{lem:common} at generic phases, or by the stars. This support
is the same for every reduced graph, by the positive measurement
parametrization in \cite[\S2.4]{Gal}. Such leaves need different white
neighbors. Consequently $w=m$, each block has one white neighbor,
and all black centers are trivalent. Parallel edges are impossible.
Varying two positive parallel weights with fixed sum preserves every
matching sum and changes their gauge-invariant ratio, contradicting
injectivity modulo gauge in the same parametrization.

For $m=2$ this yields the stars. Otherwise keep one spoke per block
and contract each onto the boundary. A black center joins three
distinct corners and divides the disk into three sectors. Each other
center lies in one sector and has its corners on that closed boundary arc.
The corresponding triangles in the convex polygon therefore have
disjoint interiors. Their number $m-2$ forces a triangulation, since
noncrossing sides extend to a triangulation with this many triangles.
The embedding fixes the order at each corner. No leg can lie between
consecutive spokes of the same block, since this would separate its
center from both other corners.

For a general reduced graph contract bivalent vertices away from the
boundary as in \cite[\S4.3]{Gal}. The neighbors are distinct by the
parallel-edge argument. Merging them preserves trips and disk faces.
The two removed edges have the same terminal pair. Each matching after
contraction lifts uniquely, since the edge at the merged vertex specifies
which neighbor remains to be matched. Thus the original vector is the
contracted vector times that common weight, also when it vanishes.
These graphs add no defined values.

Color corner $j$ by $s_{j+1}^2$. Adjacent colors differ, and by
\eqref{eq:raw} a triangulation works exactly when each triangle has
three colors. With at least three colors, fan from a uniquely colored
corner if one exists. Otherwise choose a tip whose neighbors differ.
Such a tip exists since equality of neighbors at every tip would force
period two. Removing it preserves all colors, so induction applies.
With only two colors every triangulation fails. Those two colors force
alternation, which is exactly the locus over $R$ by the directions
$[1:s_j^2]$. This proves the raw assertion and completes
Theorem~\ref{thm:classification}.
\end{proof}

A single fan does not suffice. For $s=(1,2,4,1,2,4)$ every fan contains
a diameter with equal endpoint colors, whereas the triangulations
with central triangle on the odd or on the even corners both work.
Contraction matters too. For active labels $1,2,4$ on four leaves,
subdividing the spoke at leaf $3$ by two vertices introduces two
interior edges labeled $\{1,3\}$. In the gauge $t_1=t_3=1$ their
common weight vanishes even on positive phases. The contracted graph
avoids this problem. This is why the positivity of interior weights in
\cite[Prop.~4.2]{Gal} is used here only for contracted graphs.

\section{The projective closure and the omitted locus}\label{sec:boundary}
The effective coordinates are convenient even when a cyclic minor
vanishes. The next statements are set-theoretic, and $m\ge3$.

\begin{proposition}[Cubics and boundary singularities]\label{prop:global}
In $\Gr(2,m)$ the equations for $Y$ are, for every $i<j<k<l$,
\begin{equation}\label{eq:cubic}
 p_{ij}p_{ik}p_{jk}-p_{ij}p_{il}p_{jl}
     +p_{ik}p_{il}p_{kl}-p_{jk}p_{jl}p_{kl}=0 .
\end{equation}
For $m\ge4$ the singularities are of two kinds.
\begin{itemize}
\item The columns lie on two independent axes after a row change and
are all signed unit vectors. There are $(2^{m-1}-1)2^{m-2}$ such points.
\item At least two columns are zero and the remaining columns lie
on two independent lines through zero.
\end{itemize}
For $m=3$ the whole Grassmannian is smooth.
\end{proposition}
\begin{proof}
The four-row determinants of the matrix with rows
$(x_i^2,x_i y_i,y_i^2,1)$ give \eqref{eq:cubic} up to overall sign.
They vanish for a common level-one form. Normalize any independent
pair as the first two basis columns. Eliminating their rows reduces
the equations to $\rank H\le1$, without the cyclic inequalities.

At a good parameter \eqref{eq:inv} applies. Full-rank $W(s)$ belongs
to $Y$ even when some neighboring columns are dependent, by density
of the cyclic inequalities in the torus. At $\beta=\pm2$, replace
$\beta$ by $\beta+\delta$ and $C_i$ by
$C_i/\sqrt{1+\delta h_i}$, taking the square root near one.
This preserves the level and gives the required limit. At infinity
replace $(z,0)$ and $(0,z)$ for $z\ne0$ by $(z,t^2/z)$ and
$(t^2/z,z)$, respectively, and a zero column by $(t,t)$. Rank stays
two near zero and scaling the second row by $t^{-2}$ makes all
products one. This proves sufficiency.

At rank zero the local change of variables in Theorem~\ref{thm:small}
still works. Partition the labels into two nonempty unordered blocks
and choose signs modulo simultaneous reversal on each block. The
partition is recovered by proportionality, giving the count.
The rank cone is singular there exactly for $m\ge4$.

At rank one the parameter is recovered regularly. Finite parameters
give smooth points. At infinity write $w=u/v$. Each nonzero column
outside the basis contributes one free coordinate by the implicit
function theorem. Near a zero column take $X_i=x_i$ and
$Y_i=y_i/(1-x_i^2-y_i^2)$, with derivative the identity at zero.
For $a$ zero columns the remaining equations are
\[
 X_1Y_1=\cdots=X_aY_a=w .
\]
For $a=0,1$ this is smooth. For $a\ge2$ eliminate $w$. The factor
has dimension $a+1$ (the locus $w=0$ has dimension $a$) and its
tangent space contains all $2a$ coordinate directions. These points
are singular. The incidence itself has this germ at a unique parameter,
so the resolution statement is specific to the open chart.
\end{proof}

For $m=4$ these equations identify $Y$ with the Humbert desmic cubic
line complex in \cite[\S4, eqs.~(7)--(8)]{DK}. In the basis chart
$C_3=(a,b)^{\mathsf T}$, $C_4=(c,d)^{\mathsf T}$ the cubic becomes
$ab(1-c^2-d^2)-cd(1-a^2-b^2)=0$.
There are $28$ signed two-axis nodes and six nodes with two zero
columns. In measured order only the four points of
Theorem~\ref{thm:four} pass the cyclic minor test. They are entries
11--14 of \cite[eq.~(9)]{DK}. Thus the distinction between those
four nodes and the other thirty comes from the measurement domain.

\begin{theorem}[Components of the closure of the complement]\label{thm:divisors}
View a two-plane as a projective line in $\PP^{m-1}$ and let
$\Sigma=\{[1:\eps_2:\cdots:\eps_m]:\eps_i=\pm1\}$.
The irreducible components of $Y\setminus O$ are the following divisors.
\begin{enumerate}
\item For each $\eps\in\Sigma$, the space $\Lambda_\eps\simeq\PP^{m-2}$
of lines through $\eps$.
\item For each unordered bipartition $A\sqcup B=[m]$ into nonempty
blocks, the lines joining the two complementary coordinate spaces,
a Segre variety $Q_{A,B}\simeq\PP^{|A|-1}\times\PP^{|B|-1}$.
\item For $m\ge4$, the loci $C_{i+1}=\eta C_i$ for each cyclic pair
and each $\eta=\pm1$, isomorphic to the effective closure on $m-1$ labels.
\end{enumerate}
There are seven components for $m=3$ and $2^m+2m-1$ for $m\ge4$.
In particular at four labels the closure consists of twenty planes
and three smooth quadrics.
\end{theorem}
\begin{proof}
In $U$ the line contains a sign point with second coordinate $\eps_2$
exactly when $(x_i+\eps_2 y_i)^2=1$ for every $i$. This is the
finite degenerate conic $\beta=2\eps_2$. Both signs work exactly when
$H=0$. The two sign points then differ by reversing the even signs.
The infinite parameter gives $T_m$ (empty for odd $m$).
In particular the included points on this union are exactly the lines
in $U$ containing two sign points.

Each $\Lambda_\eps$ meets $U$, as the rows $(\eps_i)$ and
$(i\eps_i)$ show. Its dense chart part lies in $Y\setminus O$, hence
so does the whole space. Each $Q_{A,B}$ belongs to $Y$ by the
deformation at infinity and misses $U$ unless the blocks alternate.
In that case its intersection with $U$ is $T_m$.
The signed duplicates lie outside $U$. Inserting and deleting the
copy are inverse by Proposition~\ref{prop:global}.

Conversely, outside $U$ choose a dependent cyclic pair and any basis
patch. At infinity distribute the columns between the axes, assigning
zeros arbitrarily. At a finite parameter both dependent columns have
level one, forcing the ratio $\pm1$. For $m=3$ a proportional pair
already leaves just two directions. This proves exhaustion.

Every listed family is irreducible of dimension $m-2$.
Two different $\Lambda_\eps$ meet in just the line joining their
sign points. A general line in one has pairwise independent columns.
A general point of $Q_{A,B}$ has two directions recovering its blocks,
with no equal or opposite columns. In the last family a general point
has only its specified dependent pair, with prescribed sign.
These distinctions give irredundancy and the stated counts.
\end{proof}

\section{What the products of diagonals remember}\label{sec:ideal}
The conic resolution records the column line of $H$. There is a
second way to resolve the same chart, using the quantities removed
in canceling the matching vectors. This section relates that
construction to the row line of $H$.

Normalize $p_{12}=1$ on $U$. In the polygon on the $m$ effective
coordinates put
\[
 f_{\mathcal T}=\prod_{\{i,j\}\in\mathcal T^\circ,\ i<j}p_{ij},
 \quad \id=(f_{\mathcal T}:\mathcal T\text{ a triangulation}),
 \quad J=(h_3,\ldots,h_m),
\]
where $\mathcal T^\circ$ denotes the diagonals.
Use the same symbols for the ideals restricted to $X$ or extended
to $P$ via $M$. Here $V_U(\id)=V_U(J)=T_m$ by coloring the vertices
by their directions as in Theorem~\ref{thm:graphs}. This is the
polygon deep locus of \cite[Lem.~3.6, Thm.~3.7]{BM}, on a slice fixing
the common Pl\"ucker scale. Equation~\eqref{eq:raw} shows that the
ideal of all raw coordinates of all graphs on $P$ is $\id\mathcal O_P$.
Indeed, after rotating the polygon by one step, each factor is a
normalized minor times a unit, the residual vector has a unit necklace
coordinate, and any additional contraction factors only multiply vectors.

\begin{theorem}[Ordinary powers]\label{thm:powers}
Let $m=2k+2$ with $k\ge1$. On $U$, on $X$ and on $P$ one has
\[
 \id\subseteq J^k,\qquad \id J^{k-1}=J^{2k-1},\qquad
 \id^q=J^{kq}\quad(q\ge2).
\]
For $k\ge2$ the inclusion is strict at every sign point on $X$ and
at every lift of such a point. In particular
$\supp_X(J^k/\id)=R$ for even $m\ge6$.
\end{theorem}

The parity count and the completion of a tree by fans are due to the
polygon argument in \cite[Part VI, \S3.2]{Tang}. That work treats
principalization and integral closures in the principal-coefficient
setting. For the ordinary powers here we need a spanning argument.

\begin{lemma}\label{lem:trees}
On $k+1$ cyclically ordered vertices with labels $z_0,\ldots,z_k$,
the products of edge differences of noncrossing spanning trees span
all degree $k$ forms in $u_i=z_i-z_{i-1}$, $1\le i\le k$.
\end{lemma}
\begin{proof}
For a monomial $u^a$ of degree $k$ set
$D_j=\sum_{i=1}^j(a_i-1)$, so $D_0=D_k=0$.
Induct on $k$, then on $\sum_j|D_j|$, with $k=1$ immediate.
An interior zero $D_j$ splits the path into two smaller paths of the
right degrees. Their trees can be joined at vertex $j$.

Otherwise a downward step is at most one, so the interior signs are
negatives followed by positives, either group possibly empty.
Choose $r$ with $D_j<0$ for $0<j<r$ and $D_j>0$ for $r\le j<k$.
Then $a_r\ge2$. If $r<k$ we have $a_k=0$, and if $r=k$ we have
$a_1=0$. Delete that unused end vertex, apply induction to $u^a/u_r$,
and attach the deleted vertex by the edge $0k$. This produces
$(z_k-z_0)u^a/u_r$ in the desired span. Since $z_k-z_0=\sum_i u_i$,
subtract the terms $u_j u^a/u_r$ for $j\ne r$. Each changes $|j-r|$
partial sums by one toward zero, so the second induction applies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:powers}]
Work near $T_m$, where all odd-even minors and the following scales
are units. Write the corners in order $O_0,E_0,\ldots,O_k,E_k$ and set
\[
 C_{O_i}=\lambda_{O_i}(1,X_i)^{\mathsf T},\qquad
 C_{E_i}=\lambda_{E_i}(Y_i,1)^{\mathsf T},\qquad X_0=Y_0=0 .
\]
The slopes generate $J$. Each same-parity chord gives the difference
of its two slopes up to a unit. If a triangulation has $\mu$ same-parity
diagonals and $\tau$ monochromatic triangles, counting incidences gives
$2\mu=2k+2\tau$. Hence $\id\subseteq J^k$.
First work formally in the $2k$ slopes. Let $\mathcal H$ be the span
of the degree $k$ products after removing units, one for each
triangulation with $\mu=k$.

\emph{Pure forms.}
A noncrossing tree on the odd vertices cuts the full polygon into
$k+1$ regions. Each touches the rim because a tree has no cycle, and
each has an even number of rim sides, since only rim sides change color.
Thus each has two. These meet at the sole even vertex in the region.
Complete by fans from those vertices. Lemma~\ref{lem:trees} now puts
all pure degree $k$ forms in either color in $\mathcal H$. Every degree
$2k-1$ monomial uses at least $k$ factors of one color, giving
$\id J^{k-1}=J^{2k-1}$ after substitution.

\emph{The square.}
By symmetry a degree $2k$ monomial has degree $b\le k$ in the $Y_i$.
Split the $X$ part into degrees $k$ and $k-b$ and expand its degree
$k$ factor into odd tree products. Fix such a tree $K$. The dual tree
joins adjacent regions at their even vertices across the edges of $K$.
Its differences are a basis for the linear forms in $Y_i$ by path
sums from $E_0$. Expand the degree $b$ part in those differences.
For each term, mark its multiplicities on the dual tree.

Start with the forest of positive-multiplicity edges and all isolated
vertices. In each component, total multiplicity minus the edge count
is nonnegative. While a component has positive surplus, add an unused
incident edge. Such an edge exists because the dual is connected and
fewer than $b\le k$ edges have been selected. The new component has the
sum of the two surpluses minus one. Stop at $b$ edges, with zero surplus
in each component.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=.88]
\foreach \f/\lab in {0/Two copies of $68$,1/Add $28$,2/Retain $35$}{
\begin{scope}[shift={({5.45*\f},0)}]
\foreach \j in {1,...,8}{\coordinate (v\j) at ({112.5-45*(\j-1)}:1.52);}
\draw[axis,thick] (v1)--(v2)--(v3)--(v4)--(v5)--(v6)--(v7)--(v8)--cycle;
\draw[sea,very thick] (v3)--(v5);
\ifnum\f=0
  \draw[sea,thick] (v1)--(v3)--(v7);
  \draw[axis,dashed] (v2)--(v8) (v6)--(v4);
\fi
\ifnum\f=1
  \draw[hot,thick] (v2)--(v8);
  \draw[axis,dashed] (v6)--(v4);
\fi
\ifnum\f=2
  \draw[hot,very thick] (v2)--(v6)--(v8);
\else
  \draw[hot,thick,double=white,double distance=1.3pt] (v6)--(v8);
\fi
\foreach \j in {1,...,8}{
  \ifodd\j \fill[sea] (v\j) circle (2.6pt);
  \else \draw[ink,fill=white,thick] (v\j) circle (2.4pt);\fi
  \node[ink,font=\small] at ({112.5-45*(\j-1)}:1.85){$\j$};
}
\node[ink,font=\small] at (0,-2.24){\lab};
\end{scope}}
\end{tikzpicture}
\caption{An odd tree with edges $13,35,37$ and its dual on the
even vertices. Adding $28$ makes a component with two edges and
total multiplicity two. The right panel shows one term after expanding
on $2,6,8$.}
\label{fig:tree}
\end{figure}

Remove the $b$ primal edges corresponding to the selected dual edges.
The new convex regions are exactly those obtained by merging the
regions in each forest component. In a component on $a+1$ even vertices
the term has degree $a$, so Lemma~\ref{lem:trees} expands it in
noncrossing trees on those vertices. Use the empty product for singletons.
The retained odd edges and these even trees give a noncrossing forest
of $k$ chords. Each region again has exactly two rim sides, now separating
two nonempty chains of constant color. Triangulate using only diagonals
between different colors by cutting ears at the junctions, shortening
a longer chain until a triangle remains. The resulting product lies in
$\mathcal H$. The removed odd factors times the reserved degree $k-b$
form give a second pure degree $k$ form in $\mathcal H$.
This proves $\id^2=J^{2k}$ after substitution. Multiplying by
$\id$ and using $\id J^{k-1}=J^{2k-1}$ gives all higher powers.
Away from $T_m$ both ideals are units.

\emph{Strictness.}
Pair the two blocks of linear forms by
$\langle X_i,Y_j\rangle=-\mathbf 1_{i\le j}$ for $i,j\ge1$.
By subtraction the pairing of $X_b-X_a$ with $Y_d-Y_c$ equals
\[
 \mathbf 1_{\{E_d\in(O_a,O_b)\}}-\mathbf 1_{\{E_c\in(O_a,O_b)\}},
\]
where the arc is forward and open. In particular it vanishes for
noncrossing chords. By the product rule the operator
$-\sum_{1\le i\le j\le k}\partial_{X_i}\partial_{Y_j}$ kills
$\mathcal H$, but takes $X_1^{k-1}Y_1$ to $-(k-1)X_1^{k-2}$.
At a sign point on $X$ restrict to $A=0$. The $h_i$ are local
coordinates there by Theorem~\ref{thm:small}, and the slopes have
the same linear parts. At a lift fix $s_2$ and use $A=\beta h$,
where the same conclusion follows from Proposition~\ref{prop:double}.
Only the minimum products can contribute to degree $k$, proving
strictness for $k\ge2$. Elsewhere on $X$, $J$ is locally principal,
since a nonzero $A_j$ makes $h$ proportional to $A$ when $h=0$.
Cancel $J^{k-1}$ in the local domain to get $\id=J^k$ there.
\end{proof}

\begin{corollary}[The second resolution]\label{cor:row}
Write $r=m-2$ and regard $h,A$ as rows. With
\[
 Z^+=\{(C,L')\in X\times\PP^{r-1}:h,A\in L'\},
\]
where $L'$ denotes a line in $\C^r$, one has, over $X$,
\[
 Z\simeq\Bl_{(h_i,A_i)}X\quad\text{for any fixed }i\ge3,\qquad
 Z^+\simeq\Bl_J X\simeq\Bl_{\id}X,\qquad
 Z\times_X Z^+\simeq\Bl_R X.
\]
The fiber of $Z^+$ over a sign point is $\PP^{m-3}$. The common
refinement has fiber $\PS\times\PP^{m-3}$ there. Moreover on the
admissible parameter space
\[
 P\times_X Z^+\simeq\Bl_{M^{-1}(R)}P\simeq\Bl_{\id\mathcal O_P}P
\]
with the reduced center $M^{-1}(R)$.
\end{corollary}
\begin{proof}
Off $R$ each incidence has a unique line, recovered regularly.
Near $R$ write $H=q l$ for a column $q$ and a row $l$ with one
entry of $l$ set to one. This gives the smooth local model
$\mathcal O_{\PP^{r-1}}(-1)^{\oplus2}$ for $Z^+$.
Keeping both lines gives $H=t q l$ with each line representative
normalized at a pivot. This is the total space locally along the
zero section of $\mathcal O_{\PS\times\PP^{r-1}}(-1,-1)$.
In particular the nonzero locus is dense and these incidences
are reduced.

On an integral variety the blowup of an ideal generated by $g_j$
is the closure of the graph of the ratios $[g_j]_j$, as follows from
the affine charts of the Rees algebra \cite{Stacks}.
The column ratios $[h_i:A_i]$ and row ratios $[h]$ give the first
two graph descriptions on dense opens. The entries of $H$ generate
the reduced ideal of $R$ by its local coordinates. Their ratios
give the Segre embedding of the two lines, proving the common
refinement assertion. The same description over $Z$ blows up its
exceptional locus, since one row generates that ideal on each
column-line patch. On $G$ it is $J$, with $A=\beta h$.
Flat base change along the \'etale cover $P\to G$ gives the reduced
center and the asserted blowup on $P$. Finally
$\id^2=J^{2k}$ identifies the ordinary blowups by taking Veronese
subalgebras of the Rees algebras. For odd $m$ both ideals are units.
\end{proof}

Both exceptional loci have codimension at least two, but for $Z^+$
the strict fiber inequality requires $2(m-3)<m-1$, which among the
even cases holds only at $m=4$. Even there the projections differ.
Along $H(t)=t q l$ with fixed $q\ne0$ and varying $[l]$ the first
limit is fixed and the second varies. It is the column line that
determines whether a conic parameter is admissible.

\section*{A note on process}
Learned Response Labs is a research collaboration between the author and AI systems. The author chose the problems and directed the research and review process. OpenAI Codex generated much of the mathematics, text and software for this paper. OpenAI Codex and Anthropic Claude Code reviewed the argument, and wording suggested by those reviews is included. The accompanying programs check the four-label example and test the graph, tree and power identities on finite examples. They do not check the proofs for all sizes, or the theorems cited from other papers.

The author decides whether to circulate the work. This document is a proof candidate pending external mathematical review.

\smallskip
\noindent{\footnotesize \copyright\ 2026 Adam Guetz.
Text and original figures licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. Original software licensed under
\href{https://www.apache.org/licenses/LICENSE-2.0}{Apache 2.0}.}


\begin{thebibliography}{9}
\raggedright
\bibitem{BM} J.~Beyer and G.~Muller, \emph{Deep points of cluster algebras},
\href{https://arxiv.org/abs/2403.15589}{arXiv:2403.15589}, \S3.
\bibitem{DK} I.~Dolgachev and S.~Kond\=o, \emph{Desmic quartic surfaces
in arbitrary characteristic},
\href{https://arxiv.org/pdf/2505.01033v3}{arXiv:2505.01033v3}, \S4.
\bibitem{Gal} P.~Galashin, \emph{Critical varieties in the Grassmannian},
Comm.\ Math.\ Phys.\ \textbf{401} (2023), 3277--3333.
All locators refer to \href{https://arxiv.org/pdf/2102.13339v2}{arXiv:2102.13339v2}.
\bibitem{allparts} A.~Guetz, \emph{The critical variety of a positroid cell:
irreducibility, equations, non-openness, and an effective positive description},
companion manuscript, 2026.
\bibitem{higher} A.~Guetz, \emph{Fibers and branches of critical measurement
maps}, companion manuscript, 2026.
\bibitem{Stacks} The Stacks Project Authors, \emph{Blowing up},
\href{https://stacks.math.columbia.edu/tag/01OF}{Tag 01OF}.
\bibitem{Tang} Q.~Tang, \emph{New Cluster Phenomena and Cluster Structures (II)},
\href{https://hexagonmath.org/pdf/2612.00818v1}{Hexagon 2612.00818v1}, Part VI.
\bibitem{Zhang} X.~Zhang, \emph{Chern classes and characteristic cycles of
determinantal varieties},
\href{https://arxiv.org/pdf/1605.05380v4}{arXiv:1605.05380v4}, \S3.
\end{thebibliography}
\end{document}